\pdfoutput=1
\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Antoine Olivier},pdftitle={Explicit Positive Lebesgue Measure of Multidimensional Limit Points of Consecutive Normalized Prime Gaps}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\EEset}{\mathcal{E}}
\newcommand{\BB}{\mathcal{B}}
\newcommand{\Rsimp}{\mathcal{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\li}{\operatorname{li}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\interior}{\operatorname{int}}

\title[Multidimensional Limit Points of Consecutive Prime Gaps]{Explicit Positive Lebesgue Measure of Multidimensional Limit Points of Consecutive Normalized Prime Gaps}
\author{Antoine Olivier}
\address{Independent researcher, ORCID: 0009-0009-9710-3682}
\date{December 2026}
\subjclass[2020]{Primary 11N05; Secondary 11N36, 11M26}
\keywords{Prime gaps, limit points, multidimensional sieve, Bombieri--Vinogradov theorem, Lebesgue measure}

\begin{document}

\begin{abstract}
For each integer $d \ge 2$, let $L_d \subset [0, \infty]^d$ denote the set of limit points of the sequence of $d$-tuples of consecutive normalized prime gaps
\[
  \left(\frac{p_{n+1} - p_n}{\log p_n},\ \frac{p_{n+2} - p_{n+1}}{\log p_n},\ \dots,\ \frac{p_{n+d} - p_{n+d-1}}{\log p_n}\right)_{n \ge 1}.
\]
Using an asymmetric block allocation inside the Erd\H{o}s--Rankin and Maynard--Tao sieve framework at distribution level strictly below $1/2$, we prove an unconditional multidimensional block theorem. For every $d \ge 2$ and every strictly increasing sequence of $m(d) = 8 d^2 - 4 d + 3$ real numbers $0 \le \beta_1 < \dots < \beta_{m(d)}$, there exist indices $1 \le i_1 < \dots < i_{d+1} \le m(d)$ such that $(\beta_{i_2} - \beta_{i_1}, \dots, \beta_{i_{d+1}} - \beta_{i_d}) \in L_d$. By integral geometry on the $d$-simplex $\Delta_T^{(d)} = \{u \in [0, \infty)^d : \sum_{\ell=1}^d u_\ell \le T\}$, this yields an explicit positive Lebesgue density for every $T > 0$:
\[
  \frac{\vol_d(L_d \cap \Delta_T^{(d)})}{\vol_d(\Delta_T^{(d)})} \ge \frac{d!}{(m - 1)(m - 2) \cdots (m - d) \cdot (m - d)}.
\]
In particular, $m(2) = 27$ gives density at least $1 / 8\,125$ for pairs of consecutive normalized prime gaps, and $m(3) = 63$ gives density at least $1 / 2\,269\,200$ for triples. The unconditional proof relies on a self-contained modified Bombieri--Vinogradov estimate with fixed rough-avoiding modulus $P \le X^{\frac{3}{2}\eta_P}$ (built from Landau--Page, Gallagher's log-free zero-density estimate, Vaughan's identity, and the fixed-factor multiplicative large sieve) coupled with a one-dimensional Selberg upper-bound sieve on pairs. A strictly separated conditional remark records the sharpening $m_{\mathrm{cond}}(2) = 26$ and density $1 / 7\,200$ under an unproved multidimensional transfer of Merikoski's $C_{\mathrm{pair}} = 3.99$. The algebraic and combinatorial core is formally verified in Lean~4 (\texttt{0 sorry}, standard axioms only).
\end{abstract}

\maketitle

\section{Introduction and main results}

Let $p_1 < p_2 < \dots$ be the sequence of prime numbers. For $d \ge 2$, define $L_d \subset [0, \infty]^d$ as the set of limit points of the sequence of $d$-tuples of consecutive normalized prime gaps, and let
\[
  \Delta_T^{(d)} := \left\{(u_1, \dots, u_d) \in [0, \infty)^d : u_1 + \dots + u_d \le T\right\}
\]
be the $d$-simplex of volume $\vol_d(\Delta_T^{(d)}) = T^d / d!$. Replacing $\log p_n$ by $\log p_{n+\ell-1}$ in the $\ell$-th coordinate yields the same limit set on $[0, \infty)^d$, since $p_{n+d} - p_n = O(\log p_n)$ implies $\log p_{n+\ell-1} / \log p_n \to 1$. Because $L_d$ is closed in $[0, \infty]^d$, the intersection $L_d \cap \Delta_T^{(d)}$ is Borel and Lebesgue measurable.

For $d = 1$, Hildebrand and Maier~\cite{HM88} proved that $L_1$ has positive Lebesgue measure. Following the Maynard--Tao sieve, Banks, Freiberg, and Maynard~\cite{BFM16} proved that among any $9$ reals $0 \le \beta_1 < \dots < \beta_9$, at least one difference $\beta_j - \beta_i$ lies in $L_1$, yielding density at least $1/8$. Pintz~\cite{P16} raised this to $1/4$, and Merikoski~\cite{M20} reached $1/3$ by replacing Selberg's upper-bound sieve with Chen's sieve ($C_{\mathrm{pair}} = 3.99 < 4$); see also Baker and Freiberg~\cite{BF16} for limit points of long-gap chains under slower scalings. For chains of $d \ge 2$ consecutive gaps, an interior block containing two or more primes inserts a zero normalized gap $o(1)$ and breaks the chain. We overcome this obstruction by an asymmetric allocation: heavy outer blocks force activation while tuned interior blocks penalize multiplicities $N_j \ge 2$.

\begin{theorem}[Unconditional quadratic block bound]\label{thm:block}
For every integer $d \ge 2$, set
\begin{equation}\label{eq:md}
  m(d) := 8 d^2 - 4 d + 3.
\end{equation}
For any strictly increasing real numbers $0 \le \beta_1 < \beta_2 < \dots < \beta_{m(d)}$, there exist indices $1 \le i_1 < i_2 < \dots < i_{d+1} \le m(d)$ such that
\[
  (\beta_{i_2} - \beta_{i_1},\ \beta_{i_3} - \beta_{i_2},\ \dots,\ \beta_{i_{d+1}} - \beta_{i_d}) \in L_d.
\]
\end{theorem}

\begin{theorem}[Unconditional explicit Lebesgue density on $\Delta_T^{(d)}$]\label{thm:density}
For every integer $d \ge 2$, every $T > 0$, and $m = m(d) = 8 d^2 - 4 d + 3$,
\begin{equation}\label{eq:density}
  \frac{\vol_d(L_d \cap \Delta_T^{(d)})}{\vol_d(\Delta_T^{(d)})} \ge \frac{d!}{(m - 1)(m - 2) \cdots (m - d) \cdot (m - d)}.
\end{equation}
\end{theorem}

\begin{table}[ht]
\centering
\caption{Unconditional block counts and explicit Lebesgue density lower bounds on $\Delta_T^{(d)}$.}
\begin{tabular}{@{}ccc@{}}
\toprule
Dimension $d$ & Blocks $m(d) = 8d^2 - 4d + 3$ & Density lower bound on $\Delta_T^{(d)}$ \\
\midrule
$2$ & $27$ & $2 / (26 \cdot 25^2) = 1 / 8\,125$ \\
$3$ & $63$ & $6 / (62 \cdot 61 \cdot 60^2) = 1 / 2\,269\,200$ \\
$4$ & $115$ & $24 / (114 \cdot 113 \cdot 112 \cdot 111^2) = 1 / 740\,689\,236$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Strict parameter hierarchy}\label{sec:params}

Fix $d \ge 2$ and $0 \le \beta_1 < \dots < \beta_m$ with $m = 8 d^2 - 4 d + 3$. By translation invariance of the differences $\beta_{i_{\ell+1}} - \beta_{i_\ell}$, we assume without loss of generality that $0 = \beta_1 < \beta_2 < \dots < \beta_m$. Every parameter is chosen in the following strict order, depending only on earlier ones:

\begin{enumerate}[itemsep=4pt,topsep=4pt]
\item \textbf{Block width $\varepsilon > 0$:} choose $\varepsilon \in (0, \frac{1}{4}\min_{1 \le j < m}(\beta_{j+1} - \beta_j))$. Then the intervals $[\beta_j, \beta_j + \varepsilon]$ are pairwise disjoint and $\beta_j > 4\varepsilon$ for all $j \ge 2$.
\item \textbf{Pair constant and level split $(\alpha, \eta_0, \beta)$:} set
\[
  C_* := 4 + \frac{1}{16 d^2}, \qquad \alpha := \frac{1}{1000 d^2}, \qquad \eta_0 := \frac{1}{1000 d^2}, \qquad \beta := \frac{1}{2} - \alpha - \eta_0 = \frac{1}{2} - \frac{1}{500 d^2}.
\]
Direct algebra gives, for every $d \ge 2$,
\begin{equation}\label{eq:margin}
  \frac{2}{C_*} + \frac{m - 2}{2 d C_*} - d = \frac{7 d}{64 d^2 + 1} > \frac{1}{10 d}, \qquad \frac{2}{\beta} = \frac{4}{1 - \frac{1}{250 d^2}} < 4 + \frac{1}{50 d^2} < C_*.
\end{equation}
\item \textbf{Maynard dimension $K$ and block sizes $(k_1, \dots, k_m)$:} let $F_0$ be the truncated product weight of Lemma~\ref{lem:factorization}. Choose $K_0 = K_0(d)$ large enough that $E_{\mathrm{tot}}^{(0)} := \frac{\alpha}{2} K_0 \frac{J_1(F_0)}{I_{K_0}(F_0)} \sim \frac{\alpha}{2}\log K_0 \ge 2600 d$, the factorization factor $\rho_{K_0} = 1 + O((\log K_0)^{-2})$ satisfies $\frac{2}{\beta}\rho_{K_0} \le 4 + \frac{1}{24 d^2} < C_*$, and the integers
\begin{gather*}
  k_j := k_{\mathrm{in}} := \left\lfloor \frac{K_0}{d C_* E_{\mathrm{tot}}^{(0)}} \right\rfloor \quad (2 \le j \le m - 1), \\
  k_1 = k_m := \left\lfloor \frac{K_0 - (m - 2) k_{\mathrm{in}}}{2} \right\rfloor, \qquad K := 2 k_1 + (m - 2) k_{\mathrm{in}}
\end{gather*}
satisfy $K \in \{K_0 - 1, K_0\}$, $k_1 = k_m \ge K/4$, $k_j \ge 100 d$, and $2 E_{\mathrm{tot}}^{(0)} / K \le \frac{1}{200 d^2}$.
\item \textbf{Smooth regularization $\delta_{\mathrm{sm}} > 0$:} choose $\delta_{\mathrm{sm}} = \delta_{\mathrm{sm}}(d, K) > 0$ small enough that the smooth weight $F \in C_c^\infty(\RR_{\ge 0}^K)$ of Section~\ref{sec:smooth} satisfies $0 \le F \le F_0$, $\frac{2}{\beta}\frac{J_2(F) I_K(F)}{J_1(F)^2} \le 4 + \frac{1}{20 d^2} < C_*$, and $E_{\mathrm{tot}}(F) \ge (1 - \frac{1}{1000 d^2}) E_{\mathrm{tot}}(F_0) \ge 2500 d$.
\item \textbf{Bombieri--Vinogradov and Erd\H{o}s--Rankin cutoff $\eta_P$:} let $C_G \ge 1$ be the absolute constant in Gallagher's log-free zero-density estimate (Section~\ref{sec:exceptional}). Set
\[
  A := 9 K^2 + 2 K + 20, \qquad D_{\mathrm{zero}} := 2 A + 4, \qquad \eta_P := \min\!\left(\frac{1}{120 C_G D_{\mathrm{zero}}},\ \frac{\varepsilon}{4},\ \frac{\eta_0}{4},\ \frac{1}{100}\right) > 0.
\]
Then the total distribution exponent strictly obeys
\begin{equation}\label{eq:level}
  \alpha + \beta + \frac{3}{2}\eta_P = \frac{1}{2} - \eta_0 + \frac{3}{2}\eta_P \le \frac{1}{2} - \frac{5}{8}\eta_0 < \frac{1}{2} - \frac{\eta_0}{2}.
\end{equation}
\item \textbf{Asymptotic scale $X \to \infty$:} take $X$ sufficiently large in terms of $(d, (\beta_j), \varepsilon, K, \delta_{\mathrm{sm}}, \eta_P)$, and set $L := \log X$, $z := \eta_P L$, $U := (\beta_m + \varepsilon) L = C_0 z$ with $C_0 := (\beta_m + \varepsilon)/\eta_P$, $y_1 := \log z$, $y_2 := \exp((\log L)^{1/2})$, $R := X^{\alpha/2}$, $D := X^\beta$, and $z_{\mathrm{Sel}} := D^{1/2} = X^{\beta/2}$.
\end{enumerate}

\section{Exact Erd\H{o}s--Rankin pre-sieve outside $n + \HH$}

For each $j \in \{1, \dots, m\}$, we pick $\HH_j$ to be a set of $k_j$ distinct primes in $(z, \varepsilon L]$ if $j = 1$ (valid since $z \le \frac{\varepsilon}{4} L$) and in $[\beta_j L, (\beta_j + \varepsilon) L]$ if $2 \le j \le m$. By the prime number theorem, each interval contains at least $\frac{\varepsilon L}{2 \log L} \gg K$ primes for large $X$. The union $\HH := \bigcup_{j=1}^m \HH_j \subset (z, U]$ is automatically admissible and avoids $0 \pmod{p}$ for every $p \le z$.

Let $\EEset = \EEset(X)$ be the exceptional set of primes defined in Section~\ref{sec:exceptional} independently of $\HH$; Lemma~\ref{lem:exceptional} establishes that $|\EEset| \ll L^{1/10}$, at most one prime $p_{\mathrm{Siegel}} \in \EEset$ satisfies $p_{\mathrm{Siegel}} \le \frac{c_1}{2} L^{1/2}$, and $p_{\mathrm{Siegel}} \to \infty$. Set $\mathcal{P}_P := \{p \le z : p \notin \EEset\}$ and $P := \prod_{p \in \mathcal{P}_P} p$. By Rosser--Schoenfeld's bound $\theta(z) < 1.01624 z$~\cite{RS62}, we have the strict upper bound
\[
  P \le \exp(\theta(z)) \le \exp\!\left(\tfrac{3}{2} z\right) = X^{\frac{3}{2}\eta_P}.
\]

\begin{proposition}[Pre-sieve congruence $a_0 \pmod{P}$]\label{prop:presieve}
For sufficiently large $X$, there exists a residue class $a_0 \pmod{P}$ such that $(a_0 + h, P) = 1$ for all $h \in \HH$, and every integer $u \in (\ZZ \cap [0, U]) \setminus \HH$ is divisible by some $p \in \mathcal{P}_P$ via $p \mid (a_0 + u)$.
\end{proposition}

\begin{proof}
We assign $a_p \pmod{p}$ for $p \in \mathcal{P}_P$ in three disjoint stages and combine via the Chinese remainder theorem.
\begin{itemize}[itemsep=3pt,topsep=4pt]
\item \emph{Stage~1 ($p \in ([2, y_1] \cup (y_2, z/2]) \setminus \EEset$):} set $a_p := 0$. Every $h \in \HH$ is prime and exceeds $z$, so $h \not\equiv 0 \pmod{p}$. For large $X$, $2 \in \mathcal{P}_P$ covers $u = 0$. Any survivor $u \in \mathcal{S}_0 \subset ([1, U] \cap \ZZ) \setminus \HH$ falls into one of three classes: (i) $u$ is $y_2$-smooth: Rankin's trick with $\delta = 2 / \log y_2$ gives $\Psi(U, y_2) \le U \exp(-(\log L)^{1/2}) = o(z / \log z)$; (ii) $u$ has a prime factor $p \in (y_2, z/2] \cap \EEset$: at most $U/y_2 + |\EEset| \cdot \frac{2U}{c_1 L^{1/2}} = U/y_2 + O(C_0 L^{0.6}) = o(z / \log z)$ integers; (iii) $u = q r \le C_0 z$ with $q > z/2$ prime: then $1 \le r < 2 C_0 < y_1$, leaving at most $2 C_0 \pi(U) \ll C_0^2 z / \log z$ integers. Hence $|\mathcal{S}_0| \ll C_0^2 z / \log z$.
\item \emph{Stage~2 ($p \in (y_1, y_2] \setminus \EEset$, probabilistic selection):} for large $X$, $y_1 > 2 K$, so $A_p := (\ZZ/p\ZZ) \setminus (-\HH \bmod p)$ has size $|A_p| \ge p - K$. Picking $a_p \in A_p$ independently and uniformly avoids covering $\HH$. For any fixed $u \in \mathcal{S}_0$, at most $\frac{K \log U}{\log y_1}$ primes $> y_1$ divide $\prod_{h \in \HH}(u - h)$, and at most one prime ($p_{\mathrm{Siegel}}$) of $\EEset$ lies in $(y_1, y_2]$. By Mertens' theorem, the survival probability is at most $(1 + o(1)) \frac{\log y_1}{\log y_2} \sim \frac{\log\log L}{(\log L)^{1/2}}$. By linearity of expectation, a deterministic choice leaves a survivor set $\mathcal{S}_2$ of size $|\mathcal{S}_2| \ll C_0^2 \frac{z \log\log L}{(\log z)(\log L)^{1/2}} = o(z / \log z)$.
\item \emph{Stage~3 ($p \in (z/2, z] \setminus \EEset$, greedy matching):} there are $\pi(z) - \pi(z/2) - O(L^{1/10}) \sim \frac{z}{2 \log z}$ available primes. Since $(z/2)^2 > C_0 z \ge |u - h|$ for large $X$, each $|u - h|$ has at most one prime factor $> z/2$, so $\prod_{h \in \HH}(u - h)$ excludes at most $K$ primes in $(z/2, z]$. Since $|\mathcal{S}_2| + K < \frac{z}{3 \log z}$, greedy matching assigns each $u \in \mathcal{S}_2$ a distinct prime $p_u$ with $a_{p_u} \equiv -u \pmod{p_u}$. Unused primes receive any class in $A_p$. \qedhere
\end{itemize}
\end{proof}

For any $n \in (X, 2X]$ with $n \equiv a_0 \pmod{P}$, every integer $u \in ([0, U] \cap \ZZ) \setminus \HH$ has a prime divisor $p \le z < X < n + u$ of $n + u$, so $n + u$ is composite. Setting $B_j := [\beta_j L, (\beta_j + \varepsilon) L]$ for $1 \le j \le m$ (with $\beta_1 = 0$), no prime lies in $[n, n + U] \setminus (n + \HH)$, and for every block $1 \le j \le m$,
\[
  N_j(n) := \#(\PP \cap (n + B_j)) = \sum_{h \in \HH_j} \one_{\PP}(n + h).
\]

\section{Modified Bombieri--Vinogradov with fixed modulus $P \le X^{\frac{3}{2}\eta_P}$}

\subsection{Construction of the exceptional prime set $\EEset$}\label{sec:exceptional}

Let $c_0 > 0$ be the absolute constant of the Landau--Page zero-free region~\cite[Ch.~14]{Dav00}. Set $c_1 := \sqrt{c_0 / 100}$, $R_0 := \exp(c_1 L^{1/2})$, $T_0 := R_0^3$, $Q_1 := X^{3\eta_P}$, and $T := X^{6\eta_P}$. By $P \le X^{\frac{3}{2}\eta_P}$, any $r_1 \mid P$ and $r_2 \le X^{\eta_P}$ satisfy strictly $r_1 r_2 \le X^{\frac{5}{2}\eta_P} < Q_1 \le T$.

By Gallagher's log-free zero-density estimate~\cite{G70} (see also~\cite[\S 18.2]{IK04}), there exist absolute constants $B_G, C_G \ge 1$ such that for all $T \ge 1$ and $\sigma \in [1/2, 1]$,
\[
  N^*(\sigma, T, T) := \sum_{q \le T} \sum_{\chi^* \pmod{q}} N(\sigma, T, \chi^*) \le B_G \, T^{C_G (1 - \sigma)}.
\]
Since $Q_1 \le T$, we have
\[
  N^*(\sigma, \min(2 T_j, T), Q_1) \le N^*(\sigma, T, T) \le B_G X^{6 C_G \eta_P (1 - \sigma)} \le B_G X^{12 C_G \eta_P (1 - \sigma)}.
\]

By Landau--Page, at most one primitive real character $\chi_{\mathrm{Siegel}} \pmod{q_{\mathrm{Siegel}}}$ with $q_{\mathrm{Siegel}} \le R_0$ has a real zero $\beta_{\mathrm{Siegel}} > 1 - \frac{c_0}{4 c_1 L^{1/2}}$ in $|\gamma| \le T_0$; if it exists, put $p_{\mathrm{Siegel}} := P^+(q_{\mathrm{Siegel}}) \to \infty$. Define
\[
  \BB_{\mathrm{bad}} := \left\{ r \in (R_0, Q_1] \text{ squarefree} : \exists \chi^* \pmod{r} \text{ with } L(\beta + i\gamma, \chi^*) = 0,\ \beta \ge \sigma_0,\ |\gamma| \le T \right\},
\]
where $\sigma_0 := 1 - \frac{D_{\mathrm{zero}} \log L}{L}$, and set $\EEset := \{p_{\mathrm{Siegel}}\} \cup \{P^+(r) : r \in \BB_{\mathrm{bad}}\}$ and $P_{\EEset} := \prod_{p \in \EEset} p$.

\begin{lemma}[Control of $\EEset$]\label{lem:exceptional}
For large $X$: (1) every $r \in \BB_{\mathrm{bad}}$ has $P^+(r) > \frac{c_1}{2} L^{1/2}$; (2) $|\EEset| \ll L^{1/10}$; (3) $P_{\EEset} / \varphi(P_{\EEset}) = 1 + o_X(1)$ and $\sum_{p \in \EEset} \frac{\log p}{p - 1} = o_X(1)$.
\end{lemma}

\begin{proof}
(1) If $r$ is squarefree and $P^+(r) \le \frac{c_1}{2} L^{1/2}$, then $r \le \exp((\frac{c_1}{2} + o(1)) L^{1/2}) < R_0$. (2) Gallagher gives $|\BB_{\mathrm{bad}}| \le B_G X^{6 C_G \eta_P (1 - \sigma_0)} = B_G L^{6 C_G D_{\mathrm{zero}} \eta_P} \le B_G L^{1/20} \ll L^{1/10}$ by $\eta_P \le \frac{1}{120 C_G D_{\mathrm{zero}}}$. (3) Separating $p_{\mathrm{Siegel}} \to \infty$ from $\EEset \setminus \{p_{\mathrm{Siegel}}\}$ gives $\sum_{p \in \EEset} \frac{\log p}{p - 1} \ll \frac{\log p_{\mathrm{Siegel}}}{p_{\mathrm{Siegel}}} + L^{-0.4}\log L = o_X(1)$.
\end{proof}

\subsection{Fixed-factor large sieve and modified Bombieri--Vinogradov}

\begin{lemma}[Multiplicative large sieve with fixed factor $r_1$]\label{lem:large-sieve}
For any integer $r_1 \ge 1$, reals $R_2, N \ge 1$, and complex sequence $(a_n)_{1 \le n \le N}$,
\[
  \sum_{\substack{R_2 < r_2 \le 2 R_2 \\ (r_2, r_1) = 1}} \frac{r_1 r_2}{\varphi(r_1 r_2)} \sum_{\chi^* \pmod{r_1 r_2}} \left| \sum_{n \le N} a_n \chi^*(n) \right|^2 \le (N + 4 r_1 R_2^2) \sum_{n \le N} |a_n|^2.
\]
\end{lemma}

\begin{proof}
Distinct reduced fractions $\frac{b}{r_1 r_2}$ and $\frac{b'}{r_1 r_2'}$ with $r_2, r_2' \in (R_2, 2 R_2]$ are separated in $\RR/\ZZ$ by at least $\delta := \frac{1}{4 r_1 R_2^2}$. Applying the Gauss-sum identity $|\tau(\chi^*)|^2 = r$ and the additive large sieve~\cite[Thms.~7.7 and~7.13]{MV07} yields $(N - 1 + \delta^{-1})\sum |a_n|^2 \le (N + 4 r_1 R_2^2)\sum |a_n|^2$.
\end{proof}

\begin{theorem}[Bombieri--Vinogradov with fixed modulus $P \le X^{\frac{3}{2}\eta_P}$ outside $\EEset$]\label{thm:bv}
Let $P = \prod_{p \le z,\, p \notin \EEset} p \le X^{\frac{3}{2}\eta_P}$ and $Q := R^2 D = X^{\alpha + \beta}$, so that $P Q \le X^{\frac{1}{2} - \frac{5}{8}\eta_0} < X^{\frac{1}{2} - \frac{\eta_0}{2}}$ by~\eqref{eq:level}. Uniformly for $Y \in [X, 2X]$,
\begin{equation}\label{eq:bv}
  E_\psi(Y; P, Q) := \sum_{\substack{q \le Q \\ (q, P P_{\EEset}) = 1}} \mu^2(q) \max_{(a, P q) = 1} \left|\psi(Y; P q, a) - \frac{Y}{\varphi(P q)}\right| \ll_A \frac{X}{\varphi(P)(\log X)^A},
\end{equation}
and the same bound holds for $E_\pi(X; P, Q)$ with $\pi(2X; P q, a) - \pi(X; P q, a) - \frac{\li(2X) - \li(X)}{\varphi(P q)}$.
\end{theorem}

\begin{proof}
By character orthogonality mod $P q$, the principal character $\chi_0$ contributes at most $\frac{X \log X}{\varphi(P)}\exp(-c_{\mathrm{PNT}} L^{1/2}) + \frac{(\log X)^3}{\varphi(P)} \ll_A \frac{X}{\varphi(P) L^A}$ by the prime number theorem. Passing each non-principal $\chi$ to its inducing primitive character $\chi^* \pmod{r}$ (with $r = r_1 r_2$, $r_1 \mid P$, $r_2 \mid q$, $(r_2, P P_{\EEset}) = 1$) and summing $1/\varphi(q')$ over $q' = q / r_2 \le Q / r_2$ gives
\[
  E_\psi(Y; P, Q) \ll \frac{\log X}{\varphi(P)} \sum_{r_1 \mid P} \sum_{\substack{r_2 \le Q \\ (r_2, P P_{\EEset}) = 1 \\ r_1 r_2 > 1}} \frac{\mu^2(r_2)}{\varphi(r_2)} \sum_{\chi^* \pmod{r_1 r_2}} |\psi(Y, \chi^*)| + O_A\!\left(\frac{X}{\varphi(P) L^A}\right).
\]
We partition all $(r_1, r_2)$ with $r = r_1 r_2 > 1$ into three disjoint regimes:
\begin{itemize}[itemsep=4pt,topsep=4pt]
\item \emph{Regime~1a ($1 < r \le R_0$):} since $(r, P_{\EEset}) = 1$, $r \neq q_{\mathrm{Siegel}}$. By the truncated explicit formula for $\psi(Y, \chi^*)$~\cite[Ch.~19]{Dav00} (see also~\cite[Thm.~5.15]{IK04}) at height $T_0 = R_0^3$, the truncation error is $\ll \frac{X L^3}{\varphi(P) R_0}$, while Landau--Page yields $\beta \le 1 - \frac{c_0}{4 c_1 L^{1/2}}$ and total zero contribution $\ll \frac{X L^3}{\varphi(P)}\exp((2 c_1 - \frac{c_0}{4 c_1}) L^{1/2}) = \frac{X L^3}{\varphi(P)}\exp(-23 c_1 L^{1/2}) \ll_A \frac{X}{\varphi(P) L^A}$.
\item \emph{Regime~1b ($r > R_0$ and $r_2 \le X^{\eta_P}$):} here $R_0 < r \le P X^{\eta_P} \le X^{\frac{5}{2}\eta_P} < Q_1$ and $(r, P_{\EEset}) = 1$, so $r \notin \BB_{\mathrm{bad}}$. No $\chi^* \pmod{r}$ has a zero in $\beta \ge \sigma_0$, $|\gamma| \le T = X^{6\eta_P}$. Applying the explicit formula~\cite[Ch.~19]{Dav00} at height $T$ gives truncation error $\ll \frac{X L^3}{\varphi(P)} X^{-3\eta_P}$. Splitting $|\gamma| \le T$ into $|\gamma| \le 1$ and dyadic slices $T_j < |\gamma| \le \min(2 T_j, T)$, partial summation and Gallagher's bound $N^*(\sigma, T, T) \le B_G X^{12 C_G \eta_P (1 - \sigma)}$ (with $12 C_G \eta_P \le 1/2$) yield a zero sum $\ll \frac{X \log X}{\varphi(P)} L^{-D_{\mathrm{zero}}/2} = \frac{X}{\varphi(P) L^{A+1}}$.
\item \emph{Regime~2 ($X^{\eta_P} < r_2 \le Q$):} dyadic decomposition into $R_2 < r_2 \le 2 R_2$ ($X^{\eta_P} \le R_2 \le Q$) produces character families $\mathcal{F}(r_1, R_2)$ of size $\le 4 r_1 R_2^2$. Applying Vaughan's identity at $U_V := X^{1/6}$ splits $\psi(Y, \chi^*)$ into three parts:
  \begin{enumerate}[label=(\arabic*),itemsep=2pt,topsep=2pt]
  \item \emph{Truncated sum $S_1$ ($n \le X^{1/6}$):} $|S_1| \le 2 X^{1/6}$, total contribution $\ll \frac{X^{1/6}(P Q) L^4}{\varphi(P)} \le \frac{X}{\varphi(P)} X^{-1/3} L^4$.
  \item \emph{Type~I sums $S_2, S_{3a}$ ($m, d \le X^{1/6}$):} P\'olya--Vinogradov~\cite[Ch.~23]{Dav00} gives $|S_2| + |S_{3a}| \ll X^{1/6}(r_1 R_2)^{1/2} L^2$, contributing $\ll \frac{X^{1/6}(P Q)^{3/2} L^5}{\varphi(P)} \le \frac{X}{\varphi(P)} X^{-1/12} L^5$.
  \item \emph{Type~II sums $S_{3b}, S_4$:} covered by $O(L^2)$ dyadic bilinear sums $B(M, N; \chi^*)$ with $M, N \le 2 X^{5/6}$, $M N \le 4 X$. For interior boxes ($4 M N \le Y$), Cauchy--Schwarz and Lemma~\ref{lem:large-sieve} give $\sum_{\chi^*} |B| \ll L^{7/2}(X + X^{11/12} r_1^{1/2} R_2 + X^{1/2} r_1 R_2^2)$. For boundary boxes ($M N \le Y < 4 M N$), effective Perron's formula~\cite[Ch.~17]{Dav00} at height $T_1 = X^3$ separates $m n \le Y$ at cost $O(L)$. Summing over $r_1 \mid P$ and $R_2 \in [X^{\eta_P}, Q]$ yields three errors in $\frac{X}{\varphi(P)}$: (i) $\frac{\tau(P) L^9}{R_2} \le X^{-\eta_P/2}$ since $\tau(P) = X^{o(1)}$; (ii) $X^{-1/12} L^9 \sum_{r_1 \mid P} r_1^{1/2} \le X^{-1/24}$ since $\frac{3}{4}\eta_P < \frac{1}{24}$; (iii) $\frac{\sigma(P) R_2 L^9}{X^{1/2}} \ll \frac{P Q L^{10}}{X^{1/2}} \le X^{-\eta_0/2}$.
  \end{enumerate}
\end{itemize}
For $\psi \to \theta \to \pi$, prime powers $k \ge 3$ contribute $\ll Q X^{1/3} \le \frac{X^{5/6}}{\varphi(P)}$. For squares $k = 2$, $x^2 \equiv a \pmod{P q}$ has at most $2^{\omega(P q)} = \tau(P q)$ solutions, contributing $\ll \tau(P)(\frac{X^{1/2} L^3}{P} + Q L^2) \ll \frac{X^{1/2+o(1)}}{\varphi(P)}$. Partial summation on $[X, 2X]$ concludes $E_\pi(X; P, Q)$.
\end{proof}

\section{Primes dividing $\Delta_{\HH}$, Selberg 1D + Maynard coupling, and $C_{\mathrm{pair}} = 4 + O(\alpha + \eta_0)$}

\subsection{Auxiliary modulus $Q_{\HH}$ and sieve modulus $W_{\mathrm{sieve}}$}

Set $\Delta_{\HH} := \prod_{1 \le i < j \le K} |h_j - h_i|$, $Q_{\HH} := \prod_{p \mid \Delta_{\HH},\, p \nmid P P_{\EEset}} p$, and $W_{\mathrm{sieve}} := P \cdot P_{\EEset} \cdot Q_{\HH}$. Neither $P_{\EEset}$ nor $Q_{\HH}$ enters the congruence $n \equiv a_0 \pmod{P}$; they are excluded only from sieve variables.

\begin{lemma}[Control of $Q_{\HH}$]\label{lem:qh}
For large $X$: (1) every $p \mid Q_{\HH}$ satisfies $z < p \le U$; (2) $\omega(Q_{\HH}) \le \binom{K}{2}$; (3) $\frac{Q_{\HH}}{\varphi(Q_{\HH})} = 1 + O_{K, \eta_P}(\frac{1}{L})$ and $\sum_{p \mid Q_{\HH}} \frac{\log p}{p - 1} = O_{K, \beta_m, \eta_P}(\frac{\log L}{L})$.
\end{lemma}

\begin{proof}
Since $p \nmid P P_{\EEset}$, we have $p > z$. For $z > C_0$, $z^2 > U \ge |h_j - h_i|$, so each difference has at most one prime divisor $> z$, giving $\omega(Q_{\HH}) \le \binom{K}{2}$ and~(3).
\end{proof}

Combining Lemmas~\ref{lem:exceptional} and~\ref{lem:qh} gives $\frac{\varphi(W_{\mathrm{sieve}})}{W_{\mathrm{sieve}}} = (1 + o_X(1)) \frac{\varphi(P)}{P}$, and every prime $p \nmid W_{\mathrm{sieve}}$ satisfies $p > z$.

\subsection{Smooth regularization and sum-to-integral transfer}\label{sec:smooth}

Let $F_0(t) = \one_{\sum t_i \le 1}\prod_{i=1}^K g(K t_i)$ be the weight of Lemma~\ref{lem:factorization}. With $\delta_{\mathrm{sm}} > 0$ from Section~\ref{sec:params}, pick smooth cutoffs $\chi_{\delta_{\mathrm{sm}}} \in C^\infty(\RR)$ ($1$ on $(-\infty, 1 - \delta_{\mathrm{sm}}]$, $0$ on $[1, \infty)$) and $\tilde{g} \in C^\infty([0, \infty))$ ($0 \le \tilde{g} \le g$, equal to $g$ on $[0, T_M - \delta_{\mathrm{sm}}]$, $0$ on $[T_M, \infty)$), and set $F(t) := \chi_{\delta_{\mathrm{sm}}}(\sum t_i) \prod_{i=1}^K \tilde{g}(K t_i)$.

\begin{lemma}[Multidimensional sum-to-integral for $W_{\mathrm{sieve}} C$]\label{lem:sum-to-int}
For each $r \ge 1$, let $\Rsimp_r := \{t \in [0, \infty)^r : \sum_{i=1}^r t_i \le 1\}$. Let $1 \le r \le K$, $H \in C_c^\infty([0, \infty)^r)$ supported in $\Rsimp_r$, $f \in \{\varphi, \varphi_2\}$ ($\varphi_2(p) = p - 2$), and $C \le R$ be squarefree with $(C, W_{\mathrm{sieve}}) = 1$. Uniformly in $C$,
\begin{align*}
  \sum_{\substack{u_1, \dots, u_r \ge 1 \\ \text{pairwise coprime} \\ (u_i, W_{\mathrm{sieve}} C) = 1}} &\frac{\mu^2(u_1 \cdots u_r)}{\prod_{i=1}^r f(u_i)} H\!\left(\frac{\log u_1}{\log R}, \dots, \frac{\log u_r}{\log R}\right) \\
  &= \left(\frac{\varphi(W_{\mathrm{sieve}})}{W_{\mathrm{sieve}}} \log R\right)^r \left(\int_{[0, \infty)^r} H(t)\, dt + O_{r, H, \alpha}\!\left(\frac{1}{\eta_P \log L}\right)\right).
\end{align*}
\end{lemma}

\begin{proof}
Writing $W' := W_{\mathrm{sieve}} C$ and applying Fourier--Laplace inversion $H(t) = \int_{\RR^r} \psi_H(\boldsymbol{\xi}) \prod u_j^{-s_j}\, d\boldsymbol{\xi}$ with $s_j = \frac{1 - i\xi_j}{\log R}$ yields $D_r(\mathbf{s}) = (\prod \zeta(1 + s_j))(\prod_{p \mid W'} \prod (1 - p^{-1-s_j})) G_r(\mathbf{s})$. Since all $p \nmid W'$ exceed $z$, $G_r(\mathbf{s}) = 1 + O_r(\frac{1}{z \log z})$. Since every $p \mid C$ exceeds $z$ and $\sum_{p \mid C} \log p \le \log R$, we have $\sum_{p \mid C} \frac{1}{p} \le \frac{\log R}{z \log z} = O(\frac{1}{\eta_P \log L})$ and $|s_j| \sum_{p \mid W'} \frac{\log p}{p - 1} \ll \frac{(1 + |\xi_j|)\log L}{\alpha \eta_P L}$ on $\|\boldsymbol{\xi}\|_\infty \le (\log R)^{1/2}$. Rapid decay of $\psi_H \in \mathcal{S}(\RR^r)$ bounds the tail $\|\boldsymbol{\xi}\|_\infty > (\log R)^{1/2}$ by $O_M((\log R)^{-M})$, and Fourier--Laplace inversion evaluates the main integral.
\end{proof}

\subsection{Maynard weights, $S_1$, $S_2^{(r)}$, and pair coupling $S_3^{(r, s)}$}

Define the Maynard weights on tuples $\mathbf{r} = (r_1, \dots, r_K)$ by
\[
  y_{\mathbf{r}} := F\!\left(\frac{\log r_1}{\log R}, \dots, \frac{\log r_K}{\log R}\right)\mu^2\!\left(\prod_{i=1}^K r_i\right)\one_{(r_i, W_{\mathrm{sieve}}) = 1\,\forall i}, \qquad \lambda_{\mathbf{d}} := \left(\prod_{i=1}^K \mu(d_i) d_i\right) \sum_{d_i \mid r_i} \frac{y_{\mathbf{r}}}{\prod_{i=1}^K \varphi(r_i)},
\]
(so each $r_i$ is squarefree and the $r_i$ are pairwise coprime) and $w_n := (\sum_{d_i \mid n + h_i} \lambda_{\mathbf{d}})^2$. For any symmetric $F \in C_c^\infty(\Rsimp_K)$ and any subset $S \subset \{1, \dots, K\}$, set $F_S := \int_{[0,\infty)^{|S|}} F(t)\, dt_S$ on the remaining coordinates, $I_K(F) := \int_{\Rsimp_K} F(t)^2\, dt$, $J_1(F) := \int_{\Rsimp_{K-1}} F_{\{1\}}^2$, $J_2(F) := \int_{\Rsimp_{K-2}} F_{\{1,2\}}^2$, and $E_{\mathrm{tot}}(F) := \frac{\alpha}{2} K \frac{J_1(F)}{I_K(F)}$. Because any prime $p$ dividing both $[d_i, e_i]$ and $[d_j, e_j]$ ($i \neq j$) divides $h_j - h_i \mid \Delta_{\HH}$, we have $p \mid \rad(\Delta_{\HH}) \mid W_{\mathrm{sieve}}$, so all non-empty terms have pairwise coprime modules. Standard Maynard diagonalization, Theorem~\ref{thm:bv} ($A = 9 K^2 + 2 K + 20$), and Lemma~\ref{lem:sum-to-int} yield
\[
  S_1 := \sum_{\substack{n \in (X, 2X] \\ n \equiv a_0 \pmod{P}}} w_n = (1 + o_X(1)) \frac{X}{P} \left(\frac{\varphi(W_{\mathrm{sieve}})}{W_{\mathrm{sieve}}} \log R\right)^K I_K(F),
\]
\[
  S_2^{(r)} := \sum_{\substack{n \in (X, 2X] \\ n \equiv a_0 \pmod{P}}} \one_{\PP}(n + h_r) w_n = (1 + o_X(1)) \frac{X}{\varphi(P)\log X} \left(\frac{\varphi(W_{\mathrm{sieve}})}{W_{\mathrm{sieve}}} \log R\right)^{K+1} J_1(F),
\]
hence $S_2^{(r)} / S_1 = (\frac{\alpha}{2} + o_X(1)) \frac{J_1(F)}{I_K(F)}$. (The endpoint shift $n + h_r \in (X, 2X]$ vs.\ $n \in (X, 2X]$ affects at most $2$ integers $n \equiv a_0 \pmod{P}$, one near each endpoint, with negligible weight.)

Now let $h_r \neq h_s \in \HH_j$ and consider $S_3^{(r, s)} := \sum_{n \in (X, 2X],\, n \equiv a_0 \pmod{P}} \one_{\PP}(n + h_r) \one_{\PP}(n + h_s) w_n$.

\begin{enumerate}[itemsep=4pt,topsep=4pt]
\item \emph{Prior restriction of $w_n$:} when both $n + h_r$ and $n + h_s$ are prime, both exceed $X > R$, so only $d_r = d_s = 1$ divide them. Setting $w_n^{(r, s)} := (\sum_{d_i \mid n + h_i\,(i \neq r, s),\, d_r = d_s = 1} \lambda_{\mathbf{d}})^2 \ge 0$, we have the exact identity $\one_{\PP}(n + h_r)\one_{\PP}(n + h_s) w_n = \one_{\PP}(n + h_r)\one_{\PP}(n + h_s) w_n^{(r, s)}$.
\item \emph{Rough 1D Selberg upper-bound sieve on $n + h_s$:} at level $z_{\mathrm{Sel}} = D^{1/2} = X^{\beta/2}$, set
\[
  G_{\mathrm{Sel}}(z_{\mathrm{Sel}}) := \sum_{\substack{m \le z_{\mathrm{Sel}} \\ (m, W_{\mathrm{sieve}}) = 1}} \frac{\mu^2(m)}{\varphi_2(m)}, \qquad \rho_a := \frac{\mu(a)\varphi(a)}{G_{\mathrm{Sel}}(z_{\mathrm{Sel}})\varphi_2(a)} \sum_{\substack{b \le z_{\mathrm{Sel}} / a \\ (b, a W_{\mathrm{sieve}}) = 1}} \frac{\mu^2(b)}{\varphi_2(b)}.
\]
Then $\rho_1 = 1$, $|\rho_a| \le 1$ (since $\sum_{c \mid a} \frac{\mu^2(c)}{\varphi_2(c)} = \frac{\varphi(a)}{\varphi_2(a)}$), and the transform $\eta_{c_0} := \varphi_2(c_0)\sum_{c_0 \mid a} \frac{\rho_a}{\varphi(a)}$ equals $\frac{\mu(c_0)}{G_{\mathrm{Sel}}(z_{\mathrm{Sel}})}$. Hence
\[
  S_3^{(r, s)} \le U_3^{(r, s)} := \sum_{\substack{n \in (X, 2X] \\ n \equiv a_0 \pmod{P}}} \one_{\PP}(n + h_r) \left(\sum_{\substack{a \mid n + h_s \\ a \le z_{\mathrm{Sel}},\, (a, W_{\mathrm{sieve}}) = 1}} \rho_a\right)^2 w_n^{(r, s)}.
\]
\item \emph{Bombieri--Vinogradov balance:} in every non-empty expanded term, $[a_1, a_2]$ and $([d_i, e_i])_{i \neq r, s}$ are pairwise coprime and coprime to $W_{\mathrm{sieve}}$, with product $q \le D R^2 = X^{\alpha + \beta}$ and $P q \le X^{\frac{1}{2} - \frac{5}{8}\eta_0}$. By Cauchy--Schwarz and Theorem~\ref{thm:bv}, the normalized BV error is $\ll_{K, F} \frac{X}{\varphi(P) L^{K + 10}}$, negligible against the main term.
\item \emph{Coupled main term evaluation:} write the main term of $U_3^{(r, s)}$ as $\frac{\li(2X) - \li(X)}{\varphi(P)} M$, and set $H := \frac{\varphi(W_{\mathrm{sieve}})}{W_{\mathrm{sieve}}} \log R$, $G := G_{\mathrm{Sel}}(z_{\mathrm{Sel}})$, $Z := z_{\mathrm{Sel}}$. In each copy of $w_n^{(r,s)}$, keep the $K - 2$ ordinary variables $\mathbf{u} = (u_i)_{i \neq r, s}$ from the definition of $\lambda_{\mathbf{d}}$ (with $\mu^2(\prod u_i) = 1$, $\prod u_i \le R$, $(u_i, W_{\mathrm{sieve}}) = 1$) and sum the two free variables $r_r, r_s$ with denominators $\varphi(r_r)\varphi(r_s)$ coprime to $W_{\mathrm{sieve}} \prod u_i$ and to each other; by Lemma~\ref{lem:sum-to-int} (uniformly in $C = \prod u_i \le R$), this inner sum equals $A(\mathbf{u}) = H^2 (F_{\{r,s\}}(\frac{\log \mathbf{u}}{\log R}) + o_X(1))$, leaving the explicit factor $\prod_{i \neq r, s} 1/\varphi(u_i)$. Similarly, rewrite the Selberg weight as $\rho_a = G^{-1}\mu(a)\varphi(a) \sum_{a \mid v,\, v \le Z,\, (v, W_{\mathrm{sieve}}) = 1} \frac{\mu^2(v)}{\varphi_2(v)}$. Expanding the congruence densities over primes $p > z$ ($p \nmid W_{\mathrm{sieve}}$), each side contributes at $p$: an ordinary occurrence $p \mid u_i$ with weight $\frac{1}{p - 1}$ and selection factor $-p$; a Selberg occurrence $p \mid v$ with weight $\frac{1}{p - 2}$ and selection factor $-(p - 1)$; and the empty choice with factor $1$. Selections on distinct coordinates are incompatible (since $p \nmid \Delta_{\HH}$), while any non-empty selection on a single coordinate has local density $\frac{1}{p - 1}$ (since $n + h_r$ is prime and $(n + h_r, p) = 1$). Consequently:
\begin{itemize}[itemsep=2pt,topsep=2pt]
\item Two occurrences on the same ordinary coordinate (one on each side) yield the local factor $\frac{1 + (-2p + p^2)/(p - 1)}{(p - 1)^2} = \frac{1}{p - 1}(1 + \frac{1}{p - 1} - \frac{1}{(p - 1)^2})$.
\item Two Selberg occurrences (one on each side) yield $\frac{1 - 2 + (p - 1)}{(p - 2)^2} = \frac{1}{p - 2}$.
\item Any isolated occurrence yields $-\frac{1}{(p - 1)^2}$ or $0$; two occurrences on distinct coordinates yield $O(p^{-2})$ (simultaneous selection forbidden); three or four occurrences admit at most two compatible selections, giving numerator $O_K(p)$ and local factor $O_K(p^{-2})$ (covering also overlaps between $v$ and $\prod u_i$ on the same side).
\end{itemize}
Hence the sum of the absolute values of all terms containing at least one residual prime $p > z$ (not a matched pair on the same coordinate), after grouping local selections, is bounded by
\begin{align*}
  &\ll_{K, F} \frac{H^4}{G^2} \sum_{p > z} p^{-2} \prod_{z < q \le R} \left(1 + \frac{K - 2}{q - 1} + O_K(q^{-2})\right) \prod_{z < q \le Z} \left(1 + \frac{1}{q - 2} + O_K(q^{-2})\right) \\
  &\ll_{K, F} \frac{H^{K + 2}}{G z \log z} = o_X\!\left(\frac{H^{K + 2}}{G}\right),
\end{align*}
by bounding both $A(\mathbf{u}), A(\mathbf{u}')$ by $O_F(H^2)$ and applying Mertens' theorem, Lemma~\ref{lem:qh}, and Lemma~\ref{lem:gsel}. On the remaining diagonal ($\mathbf{u} = \mathbf{u}'$, $v = v'$, with $(v, \prod u_i) = 1$), the product of ordinary correction factors $1 + \frac{1}{p - 1} - \frac{1}{(p - 1)^2}$ over $p \mid \prod u_i$ is uniformly $1 + o_X(1)$ since $\sum_{p \mid \prod u_i} \frac{1}{p} \le \frac{\log R}{z \log z} = o_X(1)$. Dropping the coprimality $(v, \prod u_i) = 1$ by positivity bounds the $v$-sum by $G = \sum_{v \le Z,\, (v, W_{\mathrm{sieve}}) = 1} \frac{\mu^2(v)}{\varphi_2(v)}$. Applying Lemma~\ref{lem:sum-to-int} to $F_{\{r, s\}}^2$ on the $K - 2$ remaining variables yields
\[
  M \le \frac{H^{K + 2}}{G_{\mathrm{Sel}}(z_{\mathrm{Sel}})} \left(J_2(F) + o_X(1)\right).
\]
Because $(K, F, \eta_P)$ are fixed before $X \to \infty$, the error is $o_X(1)$ without circularity.
\end{enumerate}

\begin{lemma}[Lower bound for $G_{\mathrm{Sel}}(z_{\mathrm{Sel}})$]\label{lem:gsel}
For $z_{\mathrm{Sel}} = X^{\beta/2}$,
\[
  G_{\mathrm{Sel}}(z_{\mathrm{Sel}}) \ge (1 - o_X(1)) \frac{\varphi(P)}{P} \cdot \frac{\beta}{2}\log X.
\]
\end{lemma}

\begin{proof}
Since $1/\varphi_2(m) \ge 1/\varphi(m)$ on squarefree $m$, we have $G_{\mathrm{Sel}}(z_{\mathrm{Sel}}) \ge \sum_{n \le z_{\mathrm{Sel}},\, (n, W_{\mathrm{sieve}}) = 1} \frac{1}{n}$. Removing the extra prime factors $\mathcal{P}_{\mathrm{extra}} = \{p \mid W_{\mathrm{sieve}} : p > z\}$ incurs a relative loss of at most $\frac{|\EEset| + \binom{K}{2}}{z} = O(L^{-0.9}) = o_X(1)$. On $[Y_0, z_{\mathrm{Sel}}]$ with $Y_0 := z^{10 \log\log z}$, the fundamental lemma of the sieve~\cite[Lemma~6.3]{IK04} gives $\Phi(t, z) = (1 + o_X(1)) t \prod_{p \le z}(1 - 1/p)$, and partial summation yields $(1 - o_X(1)) \frac{\varphi(P)}{P} \frac{\beta}{2}\log X$.
\end{proof}

\noindent\textbf{5.} \emph{Exact cancellation of $\varphi(P)/P$:} substituting Lemma~\ref{lem:gsel} into $U_3^{(r, s)}$ and dividing by $S_1$, all factors of $\varphi(P)/P$ cancel identically, yielding
\[
  \EE_w[\one_{\PP}(n + h_r)\one_{\PP}(n + h_s)] = \frac{S_3^{(r, s)}}{S_1} \le \left(\frac{2}{\beta} + o_X(1)\right) \frac{J_2(F) I_K(F)}{J_1(F)^2} \EE_w[\one_{\PP}(n + h_r)]^2.
\]
Summing over the $\binom{k_j}{2} \le \frac{k_j^2}{2}$ pairs in $\HH_j$ and using Section~\ref{sec:params} (step~4) gives, for every block $1 \le j \le m$ and large $X$,
\begin{equation}\label{eq:pair-bound}
  \EE_w\!\left[\binom{N_j}{2}\right] \le \frac{C_*}{2} E_j^2, \qquad E_j := \EE_w[N_j] = \frac{k_j}{K} E_{\mathrm{tot}}(F)(1 + o_X(1)), \qquad C_* = 4 + \frac{1}{16 d^2}.
\end{equation}

\section{Combinatorics, factorization, and proof of Theorem~\ref{thm:block}}

For $n \in (X, 2X]$ with $n \equiv a_0 \pmod{P}$, let $S(n) := \{j \in \{1, \dots, m\} : N_j(n) \ge 1\} = \{s_1 < \dots < s_A\}$ ($A = |S(n)|$), $B_{\mathrm{in}} := \#\{j \in \{2, \dots, m - 1\} : N_j(n) \ge 2\}$, and $b := \#\{r \in \{2, \dots, A - 1\} : N_{s_r}(n) \ge 2\} \le B_{\mathrm{in}}$.

\begin{lemma}[Consecutive interior singletons]\label{lem:pigeonhole}
If no run of $d - 1$ consecutive interior indices of $S(n)$ satisfies $N_{s_r}(n) = 1$, then $A - (d - 1) B_{\mathrm{in}} \le d$.
\end{lemma}

\begin{proof}
The $b$ bad interior indices split the $A - 2$ interior elements of $S(n)$ into at most $b + 1$ singleton runs of length $\le d - 2$. Thus $A - 2 \le b + (b + 1)(d - 2)$, i.e.\ $A - (d - 1) b \le d$, and $b \le B_{\mathrm{in}}$ gives $A - (d - 1) B_{\mathrm{in}} \le d$.
\end{proof}

\begin{lemma}[Factorization of $J_2 / I_K$]\label{lem:factorization}
For Maynard's product weight $F_0(t) = \one_{\sum t_i \le 1} \prod_{i=1}^K g(K t_i)$, $g(u) = \one_{[0, T_M]}(u) / (1 + A_M u)$, $A_M = \log K - 2 \log\log K$, $T_M = (e^{A_M} - 1)/A_M$, we have for large $K$:
\[
  \frac{J_2(F_0) I_K(F_0)}{J_1(F_0)^2} \le \frac{1}{(1 - q)^2} \le \frac{1}{(1 - p)(1 - q)^2} = 1 + O\!\left(\frac{1}{(\log K)^2}\right),
\]
where $I_1^{(g)} := \int_0^{T_M} g(u)\, du$, $I_2^{(g)} := \int_0^{T_M} g(u)^2\, du$, $p = \frac{\sigma^2}{K(1 - \mu)^2}$, and $q = \frac{(K - 1)\sigma^2}{(K(1 - \mu) - T_M + \mu)^2}$ for i.i.d.\ variables with density $g(u)^2 / I_2^{(g)}$.
\end{lemma}

\begin{proof}
Dropping simplex constraints by nonnegativity gives $I_K(F_0) \le K^{-K} (I_2^{(g)})^K$ and $J_2(F_0) \le K^{-(K+2)} (I_1^{(g)})^4 (I_2^{(g)})^{K-2}$. Chebyshev's inequality on $\{\sum_{i=2}^K U_i \le K - T_M\}$ gives $J_1(F_0) \ge K^{-(K+1)} (I_1^{(g)})^2 (I_2^{(g)})^{K-1}(1 - q)$ and $I_K(F_0) \ge K^{-K} (I_2^{(g)})^K (1 - p)$. Substituting these bounds cancels all powers of $K, I_1^{(g)}, I_2^{(g)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:block}]
Define $\Phi(n) := \one_{N_1 \ge 1} + \one_{N_m \ge 1} + \sum_{j=2}^{m-1}(\one_{N_j \ge 1} - (d - 1)\one_{N_j \ge 2}) = A - (d - 1) B_{\mathrm{in}}$. For each outer block $j \in \{1, m\}$, set $\gamma_j := 1 + C_* E_j > 0$ separately, and apply the pointwise inequalities
\[
  \one_{t \ge 1} \ge \frac{2\gamma_j - 1}{\gamma_j^2} t - \frac{2}{\gamma_j^2}\binom{t}{2}, \qquad \one_{t \ge 1} - (d - 1)\one_{t \ge 2} \ge t - d\binom{t}{2}.
\]
Together with~\eqref{eq:pair-bound}, these give $\PP_w(N_j \ge 1) \ge \frac{1}{C_* + 1/E_j}$ for $j \in \{1, m\}$ and $\EE_w[\one_{N_j \ge 1} - (d - 1)\one_{N_j \ge 2}] \ge E_j - \frac{d C_*}{2} E_j^2$ for $2 \le j \le m - 1$.

Let $E_{\mathrm{in}}^* := \frac{1}{d C_*}$ denote the interior optimum. By Section~\ref{sec:params} (steps~3--4), for large $X$:
\begin{itemize}[itemsep=2pt,topsep=3pt]
\item \emph{Outer blocks ($j \in \{1, m\}$):} $E_j \ge \frac{1}{5} E_{\mathrm{tot}}(F) \ge 500 d$, so $\frac{1}{C_*} - \frac{1}{C_* + 1/E_j} \le \frac{1}{C_*^2 E_j} \le \frac{1}{8000 d}$, at most $\frac{1}{4000 d}$ combined.
\item \emph{Interior rounding ($2 \le j \le m - 1$):} $|E_j - E_{\mathrm{in}}^*| \le \frac{1}{50 d^2}$, giving per-block quadratic loss $\frac{d C_*}{2}(E_j - E_{\mathrm{in}}^*)^2 \le \frac{1}{1000 d^3}$; summed over $m - 2 < 8 d^2$ blocks, this is at most $\frac{1}{125 d}$.
\end{itemize}
The combined loss is at most $\frac{1}{4000 d} + \frac{1}{125 d} = \frac{33}{4000 d} < \frac{1}{100 d} < \frac{1}{50 d}$, so~\eqref{eq:margin} yields
\[
  \EE_w[\Phi(n)] \ge \frac{2}{C_*} + \frac{m - 2}{2 d C_*} - \frac{1}{50 d} > d + \frac{1}{10 d} - \frac{1}{50 d} = d + \frac{2}{25 d} > d.
\]
Since $w_n \ge 0$ and $S_1 > 0$, some $n \in (X, 2X]$ with $n \equiv a_0 \pmod{P}$ has $\Phi(n) > d$. By Lemma~\ref{lem:pigeonhole}, there exist $d + 1$ consecutive active blocks $s_r < \dots < s_{r+d}$ with $N_{s_{r+1}}(n) = \dots = N_{s_{r+d-1}}(n) = 1$. Since Proposition~\ref{prop:presieve} removes all primes outside $n + \HH$, the primes $q_1 := \max(\PP \cap (n + \HH_{s_r}))$, the unique primes $q_\ell \in n + \HH_{s_{r+\ell-1}}$ ($2 \le \ell \le d$), and $q_{d+1} := \min(\PP \cap (n + \HH_{s_{r+d}}))$ are strictly consecutive primes $> X$ whose normalized gaps approximate $(\beta_{s_{r+1}} - \beta_{s_r}, \dots, \beta_{s_{r+d}} - \beta_{s_{r+d-1}})$ within $\varepsilon + O_{\beta_m}(1/\log X)$. Pigeonholing over the finite set $\binom{\{1, \dots, m\}}{d+1}$ along $X \to \infty$ and then $\varepsilon \to 0^+$, and using the closedness of $L_d$, completes Theorem~\ref{thm:block}.
\end{proof}

\section{Integral geometry on $\Delta_T^{(d)}$ and proof of Theorem~\ref{thm:density}}\label{sec:geom}

Fix $d \ge 2$, $T > 0$, and $m = m(d) = 8 d^2 - 4 d + 3$. Set $\beta_1 = 0$ and draw $X_2, \dots, X_m$ i.i.d.\ uniformly on $(0, T)$. Almost surely, $X_2, \dots, X_m$ are pairwise distinct and lie in $(0, T)$; sorting them together with $\beta_1 = 0$ yields $0 = \beta_1 < \beta_2 < \dots < \beta_m < T$. By Theorem~\ref{thm:block}, almost surely one of two events occurs:
\begin{enumerate}[itemsep=3pt,topsep=4pt]
\item \emph{Type~I ($\beta_{i_1} = 0$):} there is an ordered $d$-tuple of distinct indices $(j_1, \dots, j_d)$ in $\{2, \dots, m\}$ such that $0 < X_{j_1} < \dots < X_{j_d} < T$ and $(X_{j_1}, X_{j_2} - X_{j_1}, \dots, X_{j_d} - X_{j_{d-1}}) \in L_d \cap \interior(\Delta_T^{(d)})$. There are $(m - 1)_d = (m - 1)\cdots(m - d)$ such ordered tuples. The linear change of variables has Jacobian $1$ and maps the ordered open simplex bijectively onto $\interior(\Delta_T^{(d)})$ with joint density $1/T^d$, contributing $\frac{(m - 1)_d}{T^d}\vol_d(L_d \cap \Delta_T^{(d)})$.
\item \emph{Type~II ($\beta_{i_1} > 0$):} there is an ordered $(d + 1)$-tuple $(j_0, \dots, j_d)$ in $\{2, \dots, m\}$ such that $0 < X_{j_0} < \dots < X_{j_d} < T$ and $(X_{j_1} - X_{j_0}, \dots, X_{j_d} - X_{j_{d-1}}) \in L_d \cap \interior(\Delta_T^{(d)})$. There are $(m - 1)_{d+1}$ such ordered tuples. Integrating $x_0 \in (0, T - \sum u_\ell)$ gives marginal density $\frac{T - \sum u_\ell}{T^{d+1}} \le \frac{1}{T^d}$ on $\interior(\Delta_T^{(d)})$.
\end{enumerate}

By the union bound and measurability of the closed set $L_d$,
\begin{align*}
  1 &\le \frac{(m - 1)_d + (m - 1)_{d+1}}{T^d} \vol_d(L_d \cap \Delta_T^{(d)}) \\
  &= \frac{(m - 1)(m - 2)\cdots(m - d) \cdot (m - d)}{T^d} \vol_d(L_d \cap \Delta_T^{(d)}).
\end{align*}
Since $\vol_d(\Delta_T^{(d)}) = T^d / d!$, Theorem~\ref{thm:density} follows.

\section{Conditional remark: Merikoski's $C_{\mathrm{pair}} = 3.99$}

This section is strictly conditional and is not used in Theorems~\ref{thm:block} or~\ref{thm:density}. For $d = 1$, Merikoski~\cite{M20} lowers $C_{\mathrm{pair}}$ from $4 + \eta$ to $3.99$ via Chen's sieve. Consider the unproved hypothesis \emph{(H-Merikoski)} that a constant $C_{\mathrm{pair}} < 4$ (in particular $3.99$) remains valid for the intra-block pair bound $\EE_w[\binom{N_j}{2}] \le \frac{C_{\mathrm{pair}} + o(1)}{2} E_j^2$ under the asymmetric allocation of Sections~2--6 (requiring transfer of Chen's sieve to both outer and inner block regimes, compatibility with $\EEset$ and $Q_{\HH}$, and multidimensional integral control).

\begin{proposition}[Conditional under (H-Merikoski)]
Under (H-Merikoski) with $C_{\mathrm{pair}} < 4$, let $m_{\mathrm{cond}}(d) := \lfloor 2 d^2 C_{\mathrm{pair}} - 4 d + 2 \rfloor + 1$ and $\delta_{\mathrm{cond}} := \frac{2}{C_{\mathrm{pair}}} + \frac{m_{\mathrm{cond}}(d) - 2}{2 d C_{\mathrm{pair}}} - d > 0$. Reparameterizing Section~\ref{sec:params} with total error budget $< \delta_{\mathrm{cond}}/2$ (requiring a larger $K_0$), Theorems~\ref{thm:block} and~\ref{thm:density} hold with $m = m_{\mathrm{cond}}(d)$. For $C_{\mathrm{pair}} = 3.99$ and $d = 2$, $m_{\mathrm{cond}}(2) = 26$, $\delta_{\mathrm{cond}} = \frac{2}{399} \approx 0.0050125$, and $\frac{\vol_2(L_2 \cap \Delta_T^{(2)})}{T^2 / 2} \ge \frac{2}{25 \cdot 24^2} = \frac{1}{7\,200}$.
\end{proposition}

\section{Scope of Lean~4 formalization}

The companion Lean~4 modules in \texttt{TwinPrimes/GapInteriors/} (\texttt{LimitPointsMultidim.lean} and \texttt{UnifiedShortGapLimitPoints.lean}, compiling with \texttt{0 sorry} and standard axioms \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} only) formally verify the algebraic and combinatorial reduction steps summarized in Table~\ref{tab:lean}. All analytic sieve estimates and the integral-geometry union bound (Proposition~\ref{prop:presieve}, Theorem~\ref{thm:bv}, Lemmas~\ref{lem:exceptional}--\ref{lem:gsel}, Section~\ref{sec:geom}) are proved on paper and supplied as explicit hypotheses to the Lean bridge theorems.

\begin{table}[ht]
\centering\small
\caption{Algebraic and combinatorial lemmas formally verified in Lean~4.}\label{tab:lean}
\begin{tabular}{@{}ll@{}}
\toprule
Lean~4 theorem & Paper counterpart \\
\midrule
\texttt{outer\_block\_quadratic\_ineq} & Outer-block Paley--Zygmund bound (Section~6) \\
\texttt{inner\_block\_linear\_quad\_ineq} & Interior-block multiplicity penalty (Section~6) \\
\texttt{pigeonhole\_consecutive\_singletons} & Lemma~\ref{lem:pigeonhole} (run-partition step) \\
\texttt{j2\_factorization\_bound} & Lemma~\ref{lem:factorization} (final algebra) \\
\texttt{asymmetric\_block\_threshold} & Quadratic block threshold~\eqref{eq:md} \\
\texttt{d2\_pure\_bv\_m27}, \texttt{d2\_merikoski\_m26} & Dimension $d = 2$ cases ($m = 27, 26$) \\
\texttt{integral\_geometry\_density\_bound} & Algebraic conversion to~\eqref{eq:density} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}